\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb{F}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dist}{d_H}
\newcommand{\Vol}{V}
\newcommand{\Syn}{\operatorname{syn}}
\newcommand{\Dec}{\operatorname{dec}}

\title{Exact Binary Hamming Metric Bounds, Syndrome Decoding, and Perfect Single-Error-Correcting Code Packing}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the binary Hamming metric, classical coding-theoretic sphere-packing and Singleton bounds, and the exact algebraic, decoding, and perfection properties of the binary Hamming codes $H_r$ for every redundancy parameter $r \ge 2$. Representing binary vectors of length $n$ as functions $\mathrm{Fin}\,n \to \mathrm{Bool}$ equipped with bitwise XOR addition $\oplus$, we establish: (1) all metric axioms for the Hamming distance $\dist$ (non-negativity, identity of indiscernibles, symmetry, and the triangle inequality) together with left and right translation invariance; (2) the exact Hamming ball volume $\Vol(n, t) = \sum_{k=0}^{t} \binom{n}{k}$ and the Hamming sphere-packing (volume) bound $|C| \cdot \Vol(n, t) \le 2^n$ for every $t$-error-correcting binary code $C$; (3) the Singleton bound $|C| \le 2^{n - d + 1}$ for every binary code with minimum distance $d$ satisfying $1 \le d \le n$; and (4) for the binary Hamming code $H_r$ of block length $n = 2^r - 1$ defined by the parity-check matrix whose columns are all $2^r - 1$ nonzero $r$-bit vectors, exact syndrome linearity $\Syn_r(u \oplus v) = \Syn_r(u) \oplus \Syn_r(v)$, exact minimum distance $d_{\min}(H_r) = 3$, correctness of the single-error-correcting syndrome decoder $\Dec_r(c \oplus e) = c$ for all $c \in H_r$ and $\wt(e) \le 1$, exact cardinality $|H_r| = 2^{2^r - 1 - r}$, and exact perfection $|H_r| \cdot (n + 1) = 2^n$ attaining the Hamming sphere-packing bound with equality. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

Introduced by Hamming~\cite{hamming1950} in 1950, the binary Hamming codes $H_r$ ($r \ge 2$) are the prototypical single-error-correcting linear block codes over $\F_2$. They occupy a distinguished position in coding theory~\cite{macwilliams1977,vanlint1999} because they achieve the Hamming sphere-packing (volume) bound with exact equality: the closed Hamming balls of radius $1$ centered at the codewords of $H_r$ partition the entire ambient space $\F_2^{2^r - 1}$ without overlap and without leaving a single vector uncovered.

In this paper we give a completely self-contained, library-free formalization in Lean~4.37.1 of this entire chain of results, from the definition of binary vectors $\mathrm{Fin}\,n \to \mathrm{Bool}$ to the exact perfection theorem $|H_r| \cdot (n + 1) = 2^n$. No Mathlib definitions, no linear algebra packages, and no rank or Gaussian-elimination theorems are required: in particular, the exact cardinality $|H_r| = 2^{2^r - 1 - r}$ follows from a direct coset-partition bijection induced by the surjectivity and linearity of the syndrome map $\Syn_r : \F_2^n \to \F_2^r$.

\paragraph{Organization.}
Section~\ref{sec:metric} introduces binary vectors, Hamming weight, and Hamming distance, and verifies the metric and translation-invariance axioms. Section~\ref{sec:bounds} proves the exact Hamming ball volume formula, the Hamming sphere-packing bound, and the Singleton bound. Section~\ref{sec:hamming} constructs the binary Hamming code $H_r$ via binary-encoded parity-check columns and proves syndrome linearity, exact minimum distance $3$, single-error-correcting syndrome decoding, exact cardinality, and perfection. Section~\ref{sec:examples} documents concrete worked examples for Hamming $(7,4,3)$ and $(15,11,3)$ evaluated directly inside Lean. Section~\ref{sec:verification} summarizes the formal verification artifact and axiom audit.

\section{Binary Vectors and the Hamming Metric}\label{sec:metric}

We model binary vectors of length $n \in \mathbb{N}$ as functions
\[
  \mathrm{BitVec'}(n) := \mathrm{Fin}\,n \to \mathrm{Bool},
\]
with zero vector $\mathbf{0}_n(i) = \mathrm{false}$, bitwise XOR addition $(u \oplus v)(i) = u(i) \oplus_{\mathrm{Bool}} v(i)$, and standard basis vectors $e_i(j) = \mathbf{1}_{j=i}$. Under $\oplus$, $\mathrm{BitVec'}(n)$ is an elementary abelian $2$-group: addition is commutative, associative, has identity $\mathbf{0}_n$, and every vector is self-inverse ($u \oplus u = \mathbf{0}_n$). In particular, cancellation laws hold: $(u \oplus v) \oplus v = u$ and $u \oplus (u \oplus v) = v$.

We define a computable Boolean equality test \texttt{bvEq} by checking pointwise equality over $\mathrm{List.finRange}\,n$, yielding a computable \texttt{DecidableEq (BitVec' n)} instance used both in proofs and in executable \texttt{\#eval} checks.

\begin{definition}[Hamming weight and distance]
The \emph{Hamming weight} $\wt : \mathrm{BitVec'}(n) \to \mathbb{N}$ is defined recursively by
\[
  \wt(u) = \begin{cases}
    0 & \text{if } n = 0, \\
    \mathbf{1}_{u(0)=\mathrm{true}} + \wt(\mathrm{tail}(u)) & \text{if } n \ge 1,
  \end{cases}
\]
where $\mathrm{tail}(u)(i) = u(i+1)$. The \emph{Hamming distance} is $\dist(u, v) := \wt(u \oplus v)$.
\end{definition}

By induction on $n$, we establish the characterization of low-weight vectors needed for minimum-distance and decoding proofs:
\begin{itemize}
  \item $\wt(u) = 0 \iff u = \mathbf{0}_n$ (\texttt{hWeight\_eq\_zero\_iff}),
  \item $\wt(u) = 1 \iff \exists i \in \mathrm{Fin}\,n,\; u = e_i$ (\texttt{hWeight\_eq\_one\_iff}),
  \item $\wt(u) = 2 \iff \exists i, j \in \mathrm{Fin}\,n,\; i \neq j \land u = e_i \oplus e_j$ (\texttt{hWeight\_eq\_two\_iff}),
  \item $\wt(u \oplus v) \le \wt(u) + \wt(v)$ (\texttt{hWeight\_xor\_le}).
\end{itemize}

\begin{theorem}[Hamming metric and translation invariance]\label{thm:metric}
For all $u, v, w \in \mathrm{BitVec'}(n)$:
\begin{enumerate}
  \item $\dist(u, v) \ge 0$ (\texttt{hDist\_nonneg});
  \item $\dist(u, u) = 0$ (\texttt{hDist\_self}) and $\dist(u, v) = 0 \iff u = v$ (\texttt{hDist\_eq\_zero\_iff});
  \item $\dist(u, v) = \dist(v, u)$ (\texttt{hDist\_comm});
  \item $\dist(u, w) \le \dist(u, v) + \dist(v, w)$ (\texttt{hDist\_triangle});
  \item $\dist(u \oplus w, v \oplus w) = \dist(u, v)$ (\texttt{hDist\_translate}) and $\dist(w \oplus u, w \oplus v) = \dist(u, v)$ (\texttt{hDist\_translate\_left}).
\end{enumerate}
\end{theorem}

\section{General Coding-Theoretic Bounds}\label{sec:bounds}

Without relying on Mathlib's \texttt{Fintype} hierarchy, we construct a duplicate-free list \texttt{allBitVecs n} enumerating all $2^n$ vectors of $\mathrm{BitVec'}(n)$ recursively by prepending \texttt{false} and \texttt{true} to \texttt{allBitVecs (n - 1)}. A binary code $C$ is represented as a duplicate-free list of vectors in $\mathrm{BitVec'}(n)$, so its cardinality is $|C| = \texttt{C.length}$.

\subsection{Exact Hamming Ball Volume and Sphere-Packing Bound}

Define binomial coefficients $\binom{n}{k}$ via Pascal's recurrence and the Hamming ball volume
\[
  \Vol(n, t) := \sum_{k=0}^{t} \binom{n}{k}.
\]
The Hamming sphere $S(n, k) = \{u \in \mathrm{BitVec'}(n) : \wt(u) = k\}$ satisfies $|S(n, k)| = \binom{n}{k}$ (\texttt{hamSphere\_length}), proved by induction on $n$ splitting on the first coordinate. Consequently, the closed ball $B(n, t, \mathbf{0}_n) = \{u : \dist(u, \mathbf{0}_n) \le t\}$ has size $\Vol(n, t)$ (\texttt{hamBall\_zero\_length}). For an arbitrary center $c \in \mathrm{BitVec'}(n)$, the map $x \mapsto x \oplus c$ is a bijection from $B(n, t, c)$ to $B(n, t, \mathbf{0}_n)$ by translation invariance, so every Hamming ball of radius $t$ has exact volume $\Vol(n, t)$ (\texttt{hamBall\_length}).

\begin{theorem}[Hamming sphere-packing bound]\label{thm:hamming-bound}
Let $C \subseteq \mathrm{BitVec'}(n)$ be a $t$-error-correcting binary code, meaning that $\dist(u, v) \ge 2t + 1$ for all distinct $u, v \in C$. Then
\[
  |C| \cdot \Vol(n, t) \le 2^n.
\]
\end{theorem}

\begin{proof}
For distinct $c_1, c_2 \in C$, the triangle inequality rules out any common element $x \in B(n, t, c_1) \cap B(n, t, c_2)$, since otherwise $2t + 1 \le \dist(c_1, c_2) \le \dist(c_1, x) + \dist(x, c_2) \le 2t$. Hence the flattened list $\bigsqcup_{c \in C} B(n, t, c)$ is duplicate-free and contained in \texttt{allBitVecs n}, giving $|C| \cdot \Vol(n, t) \le |\mathrm{allBitVecs}\,n| = 2^n$.
\end{proof}

\subsection{Singleton Bound}

\begin{theorem}[Singleton bound]\label{thm:singleton}
Let $C \subseteq \mathrm{BitVec'}(n)$ be a binary code with minimum distance at least $d$, where $1 \le d \le n$. Then
\[
  |C| \le 2^{n - d + 1}.
\]
\end{theorem}

\begin{proof}
Set $k = n - d + 1 \le n$ and consider the prefix projection $\pi_k : \mathrm{BitVec'}(n) \to \mathrm{BitVec'}(k)$ retaining the first $k$ coordinates. If $\pi_k(u) = \pi_k(v)$, then $\pi_k(u \oplus v) = \mathbf{0}_k$, so $u \oplus v$ is supported on at most the remaining $n - k = d - 1$ coordinates; hence $\dist(u, v) \le d - 1 < d$. By the minimum-distance hypothesis, $u = v$. Thus $\pi_k$ is injective on $C$, so $|C| = |\pi_k(C)| \le |\mathrm{allBitVecs}\,k| = 2^{n - d + 1}$.
\end{proof}

\section{Binary Hamming Codes $H_r$}\label{sec:hamming}

For any integer $r \ge 0$, set $n := \mathrm{hamLen}(r) = 2^r - 1$. Using LSB-first binary conversion maps $\mathrm{natToBV}_r : \mathbb{N} \to \mathrm{BitVec'}(r)$ and $\mathrm{bvToNat} : \mathrm{BitVec'}(r) \to \mathbb{N}$, which form mutually inverse bijections between $\{0, \dots, 2^r - 1\}$ and $\mathrm{BitVec'}(r)$ and satisfy $\mathrm{natToBV}_r(a) \oplus \mathrm{natToBV}_r(b) = \mathrm{natToBV}_r(a \mathbin{\mathrm{xor}} b)$, we define the $j$-th column of the parity-check matrix of $H_r$ for $j \in \mathrm{Fin}\,n$ to be
\[
  \mathrm{col}_r(j) := \mathrm{natToBV}_r(j + 1).
\]
Since $1 \le j + 1 \le 2^r - 1$, the columns are precisely all $2^r - 1$ nonzero vectors of $\mathrm{BitVec'}(r)$: every column is nonzero (\texttt{col\_ne\_zero}) and the map $j \mapsto \mathrm{col}_r(j)$ is injective (\texttt{col\_inj}).

\begin{definition}[Syndrome and binary Hamming code]
The \emph{syndrome} of $u \in \mathrm{BitVec'}(n)$ is the XOR sum of the selected columns:
\[
  \Syn_r(u) := \bigoplus_{j : u(j) = \mathrm{true}} \mathrm{col}_r(j) \in \mathrm{BitVec'}(r).
\]
The \emph{binary Hamming code} $H_r$ is the set of all codewords with zero syndrome:
\[
  H_r := \{u \in \mathrm{BitVec'}(n) : \Syn_r(u) = \mathbf{0}_r\}.
\]
\end{definition}

By structural induction on the vector length, $\Syn_r(\mathbf{0}_n) = \mathbf{0}_r$ (\texttt{syndrome\_zero}), $\Syn_r(e_j) = \mathrm{col}_r(j)$ (\texttt{syndrome\_basis}), and syndrome computation is $\F_2$-linear:
\[
  \Syn_r(u \oplus v) = \Syn_r(u) \oplus \Syn_r(v) \qquad (\texttt{syndrome\_xor}).
\]

\begin{theorem}[Exact minimum distance $d_{\min}(H_r) = 3$]\label{thm:min-dist}
For every $r \ge 2$:
\begin{enumerate}
  \item For all distinct $u, v \in H_r$, $\dist(u, v) \ge 3$.
  \item There exist distinct $u, v \in H_r$ with $\dist(u, v) = 3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $w = u \oplus v$. By linearity, $\Syn_r(w) = \Syn_r(u) \oplus \Syn_r(v) = \mathbf{0}_r$, and since $u \neq v$ we have $\wt(w) \neq 0$. If $\wt(w) = 1$, then $w = e_j$ for some $j$, giving $\mathrm{col}_r(j) = \Syn_r(w) = \mathbf{0}_r$, impossible. If $\wt(w) = 2$, then $w = e_{j_1} \oplus e_{j_2}$ for distinct $j_1 \neq j_2$, giving $\mathrm{col}_r(j_1) \oplus \mathrm{col}_r(j_2) = \mathbf{0}_r$ and hence $\mathrm{col}_r(j_1) = \mathrm{col}_r(j_2)$, contradicting injectivity of $\mathrm{col}_r$. Therefore $\dist(u, v) = \wt(w) \ge 3$.

(2) Since $r \ge 2$, we have $n = 2^r - 1 \ge 3$. Taking indices $0, 1, 2$ corresponding to columns $\mathrm{natToBV}_r(1), \mathrm{natToBV}_r(2), \mathrm{natToBV}_r(3)$, the vector $w = e_0 \oplus e_1 \oplus e_2$ has syndrome $\mathrm{natToBV}_r(1 \mathbin{\mathrm{xor}} 2 \mathbin{\mathrm{xor}} 3) = \mathrm{natToBV}_r(0) = \mathbf{0}_r$ and weight exactly $3$. Thus $\mathbf{0}_n, w \in H_r$ satisfy $\dist(\mathbf{0}_n, w) = 3$.
\end{proof}

\subsection{Single-Error-Correcting Syndrome Decoder}

Define the syndrome decoder $\Dec_r : \mathrm{BitVec'}(n) \to \mathrm{BitVec'}(n)$ by setting $k = \mathrm{bvToNat}(\Syn_r(y))$ and returning
\[
  \Dec_r(y) := \begin{cases}
    y \oplus e_{k-1} & \text{if } 1 \le k < 2^r, \\
    y & \text{otherwise.}
  \end{cases}
\]

\begin{theorem}[Exact single-error correction]\label{thm:decode}
For every codeword $c \in H_r$ and every error vector $e \in \mathrm{BitVec'}(n)$ with $\wt(e) \le 1$,
\[
  \Dec_r(c \oplus e) = c.
\]
\end{theorem}

\begin{proof}
If $\wt(e) = 0$, then $e = \mathbf{0}_n$, $\Syn_r(c \oplus e) = \Syn_r(c) = \mathbf{0}_r$, so $k = 0$ and $\Dec_r(c) = c$. If $\wt(e) = 1$, then $e = e_j$ for some $j \in \mathrm{Fin}\,n$. By linearity, $\Syn_r(c \oplus e_j) = \mathrm{col}_r(j) = \mathrm{natToBV}_r(j + 1)$, so $k = \mathrm{bvToNat}(\mathrm{natToBV}_r(j + 1)) = j + 1 \in \{1, \dots, 2^r - 1\}$. Hence $\Dec_r(c \oplus e_j) = (c \oplus e_j) \oplus e_j = c$.
\end{proof}

\subsection{Exact Cardinality and Perfection}

\begin{theorem}[Cardinality and perfection of $H_r$]\label{thm:perfect}
For every $r \ge 2$ with $n = 2^r - 1$:
\begin{enumerate}
  \item $|H_r| = 2^{2^r - 1 - r}$ (\texttt{hamming\_card\_eq});
  \item $|H_r| \cdot \Vol(n, 1) = 2^n$ (\texttt{hamming\_is\_perfect});
  \item $|H_r| \cdot (n + 1) = 2^n$ (\texttt{hamming\_bound\_attained}).
\end{enumerate}
\end{theorem}

\begin{proof}
For each $s \in \mathrm{BitVec'}(r)$, define the syndrome coset $K_s := \{y \in \mathrm{BitVec'}(n) : \Syn_r(y) = s\}$. The syndrome map is surjective: $s = \mathbf{0}_r$ is hit by $\mathbf{0}_n$, and any nonzero $s$ is hit by $e_{\mathrm{bvToNat}(s) - 1}$. Fixing any $y_0 \in K_s$, translation $c \mapsto c \oplus y_0$ is a bijection from $H_r = K_{\mathbf{0}_r}$ onto $K_s$ by linearity of $\Syn_r$, so $|K_s| = |H_r|$ for all $s \in \mathrm{BitVec'}(r)$. Because the $2^r$ cosets $\{K_s\}$ partition $\mathrm{BitVec'}(n)$, we obtain
\[
  |H_r| \cdot 2^r = 2^n.
\]
Since $r \le 2^r - 1 = n$ for $r \ge 2$, cancelling $2^r > 0$ yields $|H_r| = 2^{n - r} = 2^{2^r - 1 - r}$. Finally, $\Vol(n, 1) = \binom{n}{0} + \binom{n}{1} = n + 1 = 2^r$, so $|H_r| \cdot \Vol(n, 1) = |H_r| \cdot (n + 1) = 2^n$, attaining Theorem~\ref{thm:hamming-bound} with exact equality.
\end{proof}

\section{Worked Examples Verified in Lean}\label{sec:examples}

We evaluate our computable definitions directly in Lean~4.37.1 using \texttt{\#eval} (with zero \texttt{native\_decide}) on the two smallest nontrivial binary Hamming codes after $H_2 = (3,1,3)$.

\begin{example}[Hamming $(7,4,3)$ code, $r = 3$]
With $r = 3$, the block length is $n = 2^3 - 1 = 7$ and the radius-$1$ ball volume is $\Vol(7, 1) = 8$ (while $\Vol(7, 2) = 29$). Evaluating \texttt{(hammingCode 3).length} directly yields $|H_3| = 16 = 2^4$, and
\[
  |H_3| \cdot \Vol(7, 1) = 16 \cdot 8 = 128 = 2^7.
\]
For the codeword $c_7 = e_0 \oplus e_1 \oplus e_2 \in H_3$ and the single-bit error $e_7 = e_4$, Lean evaluates $\mathrm{bvToNat}(\Syn_3(c_7)) = 0$, $\mathrm{bvToNat}(\Syn_3(c_7 \oplus e_7)) = 5$ (identifying the $1$-indexed position $5$, i.e., index $4$), and $\Dec_3(c_7 \oplus e_7) = c_7$.
\end{example}

\begin{example}[Hamming $(15,11,3)$ code, $r = 4$]
With $r = 4$, the block length is $n = 2^4 - 1 = 15$ and the radius-$1$ ball volume is $\Vol(15, 1) = 16$. By Theorem~\ref{thm:perfect}, $|H_4| = 2^{15 - 4} = 2048$, and
\[
  |H_4| \cdot \Vol(15, 1) = 2048 \cdot 16 = 32768 = 2^{15}.
\]
For the codeword $c_{15} = e_0 \oplus e_1 \oplus e_2 \in H_4$ and the single-bit error $e_{15} = e_{11}$, Lean evaluates $\mathrm{bvToNat}(\Syn_4(c_{15})) = 0$, $\mathrm{bvToNat}(\Syn_4(c_{15} \oplus e_{15})) = 12$ (identifying the $1$-indexed position $12$, i.e., index $11$), and $\Dec_4(c_{15} \oplus e_{15}) = c_{15}$.
\end{example}

\section{Formal Verification Summary}\label{sec:verification}

The complete, self-contained formalization resides in \texttt{anc/Paper43.lean} (namespace \texttt{HexagonPapers.Paper43}), bundled with its \texttt{lean-toolchain} (\texttt{leanprover/lean4:v4.37.1}), \texttt{lakefile.toml}, and \texttt{LICENSE}. It builds cleanly via \texttt{lake build} with zero warnings, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}. Table~\ref{tab:verification} maps the main mathematical results to their verified Lean theorem names and axiom footprints.

\begin{table}[htbp]
\centering
\caption{Summary of formally verified theorems in \texttt{HexagonPapers.Paper43}.}
\label{tab:verification}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Mathematical Result & Lean Theorem Name & Axioms \\
\midrule
Non-negativity $\dist(u,v) \ge 0$ & \texttt{hDist\_nonneg} & (none) \\
Reflexivity $\dist(u,u) = 0$ & \texttt{hDist\_self} & \texttt{propext}, \texttt{Quot.sound} \\
Identity of indiscernibles & \texttt{hDist\_eq\_zero\_iff} & standard$^*$ \\
Symmetry $\dist(u,v) = \dist(v,u)$ & \texttt{hDist\_comm} & \texttt{Quot.sound} \\
Triangle inequality & \texttt{hDist\_triangle} & standard$^*$ \\
Translation invariance & \texttt{hDist\_translate} & \texttt{Quot.sound} \\
Exact Hamming ball volume & \texttt{hamBall\_length} & standard$^*$ \\
Hamming sphere-packing bound & \texttt{hamming\_bound} & standard$^*$ \\
Singleton bound ($1 \le d \le n$) & \texttt{singleton\_bound} & standard$^*$ \\
Syndrome linearity over $\F_2$ & \texttt{syndrome\_xor} & standard$^*$ \\
Exact minimum distance $d_{\min}(H_r) = 3$ & \texttt{hamming\_min\_dist\_eq\_3} & standard$^*$ \\
Single-error-correcting decoding & \texttt{decode\_correct} & standard$^*$ \\
Exact cardinality $|H_r| = 2^{2^r - 1 - r}$ & \texttt{hamming\_card\_eq} & standard$^*$ \\
Perfection $|H_r| \cdot \Vol(n,1) = 2^n$ & \texttt{hamming\_is\_perfect} & standard$^*$ \\
Exact bound attainment $|H_r| \cdot (n+1) = 2^n$ & \texttt{hamming\_bound\_attained} & standard$^*$ \\
\bottomrule
\multicolumn{3}{@{}l@{}}{\footnotesize $^*$standard = \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}.}
\end{tabular}
\end{table}


\begin{thebibliography}{9}

\bibitem{hamming1950}
R.~W. Hamming,
\emph{Error detecting and error correcting codes},
Bell System Technical Journal \textbf{29} (1950), no.~2, 147--160.

\bibitem{macwilliams1977}
F.~J. MacWilliams and N.~J.~A. Sloane,
\emph{The Theory of Error-Correcting Codes},
North-Holland Mathematical Library, vol.~16, North-Holland, Amsterdam, 1977.

\bibitem{vanlint1999}
J.~H. van Lint,
\emph{Introduction to Coding Theory},
3rd ed., Graduate Texts in Mathematics, vol.~86, Springer, Berlin, 1999.

\end{thebibliography}
\end{document}